\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\N}{\operatorname{N}}\newcommand{\house}[1]{\overline{\lvert #1\rvert}}
\title{Old chord lengths seen from an axis of an odd regular polygon}
\author{\small Michael Haislip --- project initiator and coordinator\\\small No human mathematical authorship claimed\\\small Project contact: \href{mailto:michael.haislip.research@gmail.com}{michael.haislip.research@gmail.com}}
\date{Final release prepared for approval, 14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $m\ge5$ be odd. A point on a symmetry axis of the regular $m$-gon,
other than a vertex, sees at most two of its old chord lengths. Two occur
precisely when $3\mid m$ and, after putting the vertices on the unit circle
and the axis through $1$, its signed coordinate is $-2\cos(2\pi j/m)$,
with the orders $1$ and $3$ excluded. There are $(m-3)/2$ such points on
each axis. We obtain this from an exact square classification in odd real
cyclotomic fields. The arithmetic proof specializes an existing
small-house classification; its remaining steps are a power-map identity,
a four-term conductor argument, and fourteen finite exact norm checks.
We deduce sharp lower bounds for the number of new distances from a
noncentral point, and a restricted consequence for the distance
multiplicity problem known as Erd\H{o}s problem 132. This draft records
its external classification dependency, partial formal verification,
computational certificates, and unresolved priority and source-version
questions. It makes no claim to solve the unrestricted distance problem.
\end{abstract}

\section{Statements and context}
Write $\mu_m=\{x\in\C:x^m=1\}$, $C_x=x+x^{-1}$,
$E_m=\Q(\zeta_m)$, and $F_m=\Q(\zeta_m+\zeta_m^{-1})$.
An \emph{old distance} is a nonzero chord length between vertices of
$\mu_m$. A point \emph{matches} such a distance if its distance to some
vertex equals it; matches count distinct lengths, not incidences.

\begin{theorem}[Arithmetic classification]\label{thm:arith}
Let $m$ be odd, $x,z\in\mu_m$, and $z\ne1$. Then
\[
 A(x,z)=C_x^2+4-4C_z
\]
is a square in $F_m$ if and only if at least one of the following holds:
\begin{enumerate}
\item $z\in\{x,x^{-1}\}$;
\item $3\mid m$ and $z\in\{x^2,x^{-2}\}$;
\item $\ord(x)=3$ and $\ord(z)=7$.
\end{enumerate}
These alternatives need not be disjoint. In particular $x=1$ never occurs.
\end{theorem}

\begin{theorem}[Axis matches and sharp distance bound]\label{thm:geom}
Let $m\ge5$ be odd, with vertices $\mu_m$. On the real symmetry axis,
a point $r\in\R\setminus\{1\}$ matches at most two old distances.
Exactly two occur if and only if
\[
 3\mid m,\qquad r=-C_y,\quad y\in\mu_m,\quad y\ne1,\quad\ord(y)\ne3.
\]
There are $(m-3)/2$ such points on each axis when $3\mid m$, and none
otherwise. Every noncentral point other than a vertex, anywhere in the
plane, creates at least
\[
 L_m=\begin{cases}(m-3)/2&3\mid m,\\(m-1)/2&3\nmid m\end{cases}
\]
distinct distances absent from the polygon. For each $m$ its stated bound is attained.
The center creates exactly one new distance.
\end{theorem}

For $3\mid m$, the noncentral points attaining $L_m$ are exactly the
listed double-match points on the axes. When $3\nmid m$, all minimizers
lie on axes and have exactly one match. An explicit complete, finite
solution-set description on the real axis is
\begin{equation}\label{eq:single}
\left\{\frac{C_x\pm\sqrt{A(x,z)}}2:
 x,z\in\mu_m,\ z\ne1,\ A(x,z)\ge0\right\}\setminus\{0,1\}.
\end{equation}
The square root in this formula is the usual real one; no cyclotomic
field membership is asserted for these one-match points.

\begin{corollary}[A regular-core consequence]\label{cor:erdos}
Let a planar set consist of a regular odd $m$-gon, $m\ge5$, and $t$
additional distinct points, none a vertex. If
\[
 1\le t\le \begin{cases}m-5&3\mid m,\\m-3&3\nmid m,\end{cases}
\]
then at least two of its distances occur on at most $n=m+t$ unordered
pairs of points.
\end{corollary}

The general multiplicity question has no regular-core hypothesis.
The odd regular polygon's multiplicity pattern motivates
Erd\H{o}s--Pach \cite[Problem~4(iv), p.~268]{ErdosPach1990}, which
asks whether every non-diameter length can occur more than $n$ times.
We use the later negative conjecture of Erd\H{o}s--Fishburn
\cite[Conjecture~4, p.~146]{ErdosFishburn1995}, with its explicit
$n\ge5$ restriction. Recent
results include the convex case and bounds in terms of convex
layers \cite{ClemenDumitrescuLiu2025}; those layer inequalities do not
automatically cover the configurations in Corollary~\ref{cor:erdos}.
Related cyclotomic methods occur in polygon diagonal ratios
\cite{GrubbWolird2021} and diagonal concurrency
\cite{PoonenRubinstein1998}, but those statements concern different
incidences. Few-distance extensions of polygons belong to an older
literature \cite{ErdosFishburn1996}. No complete priority clearance is
claimed here. The $n=6,7$ cases of the corollary are already
consequences of classical small-configuration results, as noted below;
no novelty is asserted for those boundary cases.

The external arithmetic input is the classification of small
cyclotomic integers by Bajpai, Das, Kedlaya, Le, Lee, Leudi\`ere and
Mello \cite{BDKLLLM2025}. We use Theorem~4.4 and Table~1, the parameter
families stated in Theorem~1.1, Lemma~2.3 and Proposition~2.7 of the
retrieved preprint PDF, dated
24 October 2025. A published version is listed under
DOI~10.1515/crelle-2026-0096; comparison with its full text remains
pending. The geometric specialization and its elementary reductions,
rather than that general classification, are the contribution under
investigation. The order-$21$ exception is inherited from a known
small-house class, not a newly discovered cyclotomic exception.

\section{The norm-of-a-chord reduction}\label{sec:house}
We first state the external input explicitly, using the numbering of
the pinned PDF. Two cyclotomic numbers are \emph{equivalent} if one
is a root-of-unity multiple of a Galois conjugate of the other. The
\emph{minimal level} of $\alpha$ is the least positive $N$ such that
$\alpha$ is equivalent to an element of $E_N$; it is odd or divisible
by $4$. Write $\house\alpha=\max_\sigma|\sigma(\alpha)|$ and
$M(\alpha)=[K:\Q]^{-1}\sum_{\sigma:K\hookrightarrow\C}
|\sigma(\alpha)|^2$, for any cyclotomic field $K$ containing it.
These are invariant under equivalence and enlargement of $K$.

Theorem~4.4 of \cite{BDKLLLM2025} asserts the following: a cyclotomic
integer with $\house\alpha^2<5.01$ and $M(\alpha)<13/4$ is either
a sum of at most two roots of unity, equivalent to
$1+\zeta_N-\zeta_N^{-1}$, equivalent to
$(\zeta_5+\zeta_5^4)+(\zeta_5^2+\zeta_5^3)\zeta_N$, or equivalent
to a row of Table~1. Here $N$ is arbitrary; no squarefree-conductor
or other conductor restriction is imposed. The five rows of that
table with $\house\alpha^2<4$ have minimal levels
$7,11,13,35,21$, with squared houses respectively
$2,3,3,3,4\cos^2(\pi/14)$. The representatives are specified below.
The theorem's reference to its Theorem~1.2 identifies the table, and
the two families are those of its Theorem~1.1.

Complex conjugation commutes with every embedding of a cyclotomic
field. Its real subfield is totally real. Roots of unity in an odd
cyclotomic field have order dividing twice its conductor; in particular
$i\notin E_m$ for odd $m$. We use the cyclotomic degree formula and
the fact that $E_H/\Q$ is unramified at rational primes not dividing
$H$; these are the standard field facts needed below.

Suppose $A(x,z)$ has a square root in $F_m$. Put
\[
 r=\frac{C_x+\sqrt A}{2},\qquad \gamma=r-x.
\]
The element $r$ is integral: it satisfies the monic equation
\begin{equation}\label{eq:quadratic}
 r^2-C_xr+C_z-1=0.
\end{equation}
Consequently $\gamma$ is a cyclotomic integer and
\begin{equation}\label{eq:norm}
 \gamma\bar\gamma=(r-x)(r-x^{-1})=2-C_z.
\end{equation}
If $q=\ord(z)>1$, then $q$ is odd. Every embedding sends $z$ to a
primitive $q$th root, and hence
\[
 \house\gamma=2\cos\frac\pi{2q}<2,\qquad
 M(\gamma)=2-\frac{2\mu(q)}{\varphi(q)}\le3<\frac{13}{4}.
\]
Here $M$ denotes the average squared absolute value of the conjugates;
the trace formula is the Ramanujan sum. Thus all the strict hypotheses
of the cited Theorem~4.4 hold, for every $q$, not merely small $q$.

\begin{lemma}[Specializing the external list]\label{lem:list}
Under \eqref{eq:norm}, either $\gamma$ is a sum of at most two roots
of unity, or it is a root-of-unity multiple of a Galois conjugate of
one of the following representatives. In the first three rows $q=3$;
in the last row $q=7$.
\begin{center}\begin{tabular}{cll}
\toprule $h$ & $\alpha_h\in E_h$ & $\alpha_h\bar\alpha_h$\\\midrule
11 &$1+\zeta+\zeta^2+\zeta^4+\zeta^7$ & $3$\\
13 &$1+\zeta+\zeta^3+\zeta^9$ & $3$\\
35 &$1-\zeta+\zeta^7-\zeta^{11}-\zeta^{16}$ & $3$\\
21 &$1-\zeta-\zeta^{13}$ & $2-\zeta^3-\zeta^{-3}$\\\bottomrule
\end{tabular}\end{center}
In each row $\zeta$ has order $h$.
\end{lemma}
\begin{proof}
Equivalence in the external theorem permits Galois conjugacy and a
root-of-unity factor. Table~1 has just five entries of house less than
$2$: levels $7,11,13,35,21$. The level-$7$ entry has constant squared
absolute value $2$, which would force $C_z=0$ and $q=4$, impossible.
The other entries give the displayed table by multiplication modulo
$\Phi_h$.

It remains to account for the two parameter families of that theorem,
so this is a completeness argument, not a selection of examples.
For $1+\zeta_N-\zeta_N^{-1}$ the house condition allows exactly
$N=1,2,8,12,20$. Indeed its squared house is
$1+4\cos^2(\pi/D(N))$, where
\[
D(N)=\begin{cases}2N&N\text{ odd},\\N&N\equiv2\pmod4,\\
N/4&N\equiv4\pmod8,\\N/2&8\mid N.\end{cases}
\]
For positive $D$, the inequality is equivalent to $D\in\{2,3,4,5\}$;
$D=1$ gives $5$. The cases $N=1,2$ are units and are already sums
of at most two roots. The other three have minimal levels $8,4,20$;
the $N=12$ member is $1+i$, itself already a sum of two roots.
For the family
$(\zeta_5+\zeta_5^4)+(\zeta_5^2+\zeta_5^3)\zeta_N$, the squared
house is $1+4\cos^2(\pi/D(2N))$. Its allowed parameters are exactly
$N=1,4,6,10$. The first is a unit, the last is a sum of two roots,
and the middle cases have minimal levels $20,15$. The level-$15$
case has constant norm $2$, so is excluded as above. The minimal
levels divisible by $4$ cannot occur in $E_m$: Lemma~2.3 and Proposition~2.7 of the
source say that the minimal level divides the ambient conductor and
give precisely these levels. This exhausts both families and Table~1.
The displayed norms give $C_z=-1$ in the constant-$3$ cases, hence
$q=3$, and order $7$ in the last case.
\end{proof}

\begin{remark}[A source transcription issue]
The preprint's Corollary~4.7(a) prints $1-\zeta_{21}+\zeta_{21}^{13}$.
Its height is $10/3$, whereas the stated height there is $7/3$.
Tables~1 and~4 print the minus-sign representative in
Lemma~\ref{lem:list}, whose height is $7/3$. Our deduction uses
Theorem~4.4 and Table~1 directly, not that corollary or the
hash-based identifications in Table~4. The exact polynomial norm and
both height calculations are included in the reproducibility package.
\end{remark}

\section{The split case: a power-map argument}\label{sec:split}
If $\gamma=a+b$ is a sum of two roots of unity, \eqref{eq:norm} gives
$a/b+b/a=-C_z$. The quadratic equation for $a/b$ implies
$a/b=-z$ or $-z^{-1}$. Thus $\gamma/(1-z)$ is a root of unity,
up to inversion of $z$. This quotient already belongs to $E_m$.
Zero or one summand would give $C_z=2$ or $1$, both impossible here.
Set $u=-\gamma/(1-z)$. Reality of $r=x-u(1-z)$ gives
\begin{equation}\label{eq:reality}
 x-x^{-1}=u(1-z)-u^{-1}(1-z^{-1}).
\end{equation}

Write $u=sw$, where $s\in\{1,-1\}$ and $w$ has odd order in
$E_m$. The automorphism $\sigma_2$ squares odd roots and fixes $s$.
Define
\[
 B_n=w^n(1-z^n)-w^{-n}(1-z^{-n}),\qquad v=w^2z.
\]
Equation~\eqref{eq:reality} and its $\sigma_2$ image give
$x-x^{-1}=sB_1$ and $x^2-x^{-2}=sB_2$. Therefore
\begin{equation}\label{eq:bidentity}
 B_2^2=B_1^2(B_1^2+4).
\end{equation}
Since $v$ has odd order, $v\ne-1$, and
$B_1=(1-z)(v+1)/(wz)\ne0$. Substituting this and
$B_2=(1-z^2)(v^2+1)/(w^2z^2)$ in \eqref{eq:bidentity}, clearing
denominators, and using $w^2z=v$, gives
\begin{align}\label{eq:factor}
0&=(1+z)^2(v^2+1)^2-(1-z)^2(v+1)^4-4vz(v+1)^2\notag\\
 &=-4(z-v)(vz-1)(v^2+v+1).
\end{align}
This is a polynomial identity; it is also checked in Lean.

If $v=z$, odd order and $w^2=1$ give $w=1$.
If $vz=1$, odd order similarly gives $wz=1$.
In both cases $B_1=z^{-1}-z$. For odd roots, equality
$a-a^{-1}=b-b^{-1}$ implies $a=b$: the other factor would give
$ab=-1$, impossible. Thus $x=z^{\pm1}$.

Otherwise $v=\omega$ is a primitive cube root. Put $a=\omega w$;
then $z=\omega w^{-2}=a^{-2}$, and direct simplification gives
\[
 B_1=-(a-a^{-1}),\qquad B_2/B_1=a+a^{-1}.
\]
The two equations for $x$ imply $C_x=B_2/B_1$, whence
$x=a^{\pm1}$ and $z=x^{\pm2}$. The presence of $\omega$ in
$E_m$ forces $3\mid m$. This proves necessity in the split case.

\section{Conductor control and finite obstructions}\label{sec:phase}
We give the conductor step rather than treating the phase in an
equivalence class as automatically harmless. The following is the
usual cyclotomic linear-independence argument behind Mann-type
short-relation bounds; see Zannier's discussion of rational and
number-field coefficients \cite[pp.~488--490]{Zannier1995}.
It is an elementary special case of that standard conductor method;
no external relative version
is required as a premise.

\begin{lemma}[Relative short-relation bound]\label{lem:mann}
Let $h$ be odd. If $\sum_{j=1}^k a_j\rho_j=0$ is a minimal vanishing
relation with nonzero $a_j\in E_h$ and odd-order roots $\rho_j$,
then each $\rho_i/\rho_j$ has order dividing
\[
 H=h\prod_{\substack{p\le k\text{ odd prime}\\p\nmid h}}p.
\]
Minimal means that no nonempty proper subset of terms sums to zero.
\end{lemma}
\begin{proof}
Divide by one $\rho_j$ and let $N$ be the least common multiple of
the resulting orders. If $p^a\parallel N$ has $a>v_p(h)$ and $a\ge2$,
put $L=\operatorname{lcm}(h,N)$. The extension
$E_L/E_{L/p}$ has degree $p$, with basis
$1,\zeta_{p^a},\ldots,\zeta_{p^a}^{p-1}$. Grouping terms according
to the exponent of $\zeta_{p^a}$ modulo $p$ makes every group sum
zero. Minimality forces one group. Since the normalized list includes
$1$, all ratios then have smaller $p$-power order, a contradiction.
Thus an additional prime outside $h$ can occur only to its first
power. For such a prime $p$, the degree is $p-1$, and
$\Phi_p=1+T+\cdots+T^{p-1}$ is the minimal polynomial over $E_{L/p}$.
The grouped coefficients are consequently all equal. If they vanish,
the preceding minimality argument applies; otherwise all $p$ groups
are nonempty, so $p\le k$. This proves the stated divisibility.
\end{proof}

First dispose of $x=1$. Choose $y\in\mu_m$ with $y^2=z$.
Then $A=-4(y-y^{-1})^2$, with $y-y^{-1}\ne0$. A square root in
$F_m$ would therefore put $i$ in $E_m$, a contradiction.

For any nonsplit representative of Lemma~\ref{lem:list}, absorb its
Galois conjugacy into its choice and write $\gamma=\eta\alpha_h$.
The root $\eta=\gamma/\alpha_h$ belongs to $E_{\operatorname{lcm}(m,h)}$,
so is a sign times an odd-order root. Reality gives
\begin{equation}\label{eq:four}
 x+\eta\alpha_h-x^{-1}-\eta^{-1}\bar\alpha_h=0.
\end{equation}
This four-term relation is minimal. A two-term cancellation mixing
an $x$ term and an $\alpha_h$ term would force $|\alpha_h|=1$,
whereas its norm is $3$ or $2-C_z$ with $q=7$. The only remaining
two-plus-two partition forces $x=x^{-1}$, already excluded. A
three-term cancellation would leave a nonzero singleton.
Absorb the sign of $\eta$ into the coefficients and apply
Lemma~\ref{lem:mann} with $k=4$. In particular $x^2,\eta^2\in\mu_H$,
where $H=\operatorname{lcm}(3,h)$. Odd order gives $x\in\mu_H$ and
$\eta\in\mu_{2H}$. It follows that
\begin{equation}\label{eq:descent}
 r,\sqrt A\in E_H,\qquad \ord(x)\mid H.
\end{equation}

\subsection{\texorpdfstring{The three norm-$3$ cores}{The three norm-3 cores}}
Here $C_z=-1$. If $e=\ord(x)=3$ we are in the first alternative of
Theorem~\ref{thm:arith}. All remaining divisors $e>1$ of $H$ are
listed below. Put $N_e=\N_{F_e/\Q}(C_x^2+8)$ and $b_e=\lfloor\sqrt{N_e}\rfloor$.
\begin{center}\small\begin{tabular}{rrrr}
\toprule $e$ & $H$ & $N_e$ & $b_e$\\\midrule
5&105&89&9\\7&105&881&29\\11&33&86329&293\\
13&39&854569&924\\15&105&10561&102\\21&105&1034881&1017\\
33&33&9936928321&99684\\35&105&974711041921&987274\\
39&39&973717567681&986771\\
105&105&712568930808430743505921&844137980906\\\bottomrule
\end{tabular}\end{center}
Each row satisfies $b_e^2<N_e<(b_e+1)^2$ and $\gcd(N_e,H)=1$.
Thus some rational prime $\ell\nmid H$ has odd valuation in $N_e$.
The norm valuation formula
$v_\ell(N_e)=\sum_{\mathfrak p\mid\ell} f_{\mathfrak p}v_{\mathfrak p}(A)$
shows that some $v_{\mathfrak p}(A)$ is odd. The extension
$E_H/F_e$ is unramified there, since $\ell\nmid H$. The valuation
stays odd in $E_H$, contradicting \eqref{eq:descent} and squareness.
Nonsquareness of the norm alone would not suffice in an arbitrary
larger field; the coprimality and unramified step are essential.

Here is a reproducible integer calculation of the entire norm table,
independent of numerical approximations. Let $a=5+2\sqrt6$, so
$a+a^{-1}=10$. Factoring
\[
 C_x^2+8=a^{-1}(a+x^2)(a+x^{-2})
\]
over all primitive $e$th roots gives
$N_e=a^{-\varphi(e)/2}\Phi_e(-a)$. For odd $n$,
\[
 U_n=\prod_{\substack{d\mid n\\d>1}}N_d
 =a^{-(n-1)/2}\frac{a^n+1}{a+1},\qquad
 U_1=1,\quad U_3=9,\quad U_n=10U_{n-2}-U_{n-4}.
\]
Successive exact division over proper divisors recovers every $N_e$.
An independent multiplication-matrix determinant calculation agrees.

\subsection{\texorpdfstring{The level-$21$ core}{The level-21 core}}
Here $H=21$ and $e=\ord(x)\in\{3,7,21\}$.
For $e=7$, normalize $x$ to a primitive seventh root. Up to inversion
the target exponents are $1,2,3$. The first two are the first two
alternatives of Theorem~\ref{thm:arith}, with the following necessary
check in the second case: $A=-3(x-x^{-1})^2$, and $x\ne1$, so a
square root of $A$ in $F_m$ puts $\sqrt{-3}$ in $E_m$. A primitive
cube root then belongs to $E_m$, forcing $3\mid m$.
For the third target the norm of
$C_x^2+4-4C_{x^3}$ in $F_7$ is $-91$. Some real conjugate is
negative, excluding a square in any totally real extension.
For $e=21$, normalize $x=\zeta_{21}$. The target exponents are
$3,6,9$, up to inversion, and the respective norms in $F_{21}$ are
\[
 27133,\qquad -15539,\qquad -20439.
\]
They are nonsquares in $\Q$, excluding a square in $F_{21}$; by
\eqref{eq:descent} a real root in $E_{21}$ would belong to $F_{21}$.
These four determinants are computed from the minimal polynomials
of $C_{\zeta_7}$ and $C_{\zeta_{21}}$, respectively:
\[
 T^3+T^2-2T-1,\qquad T^6-T^5-6T^4+6T^3+8T^2-8T+1.
\]
For a target exponent $j$, compute $S_0=2,S_1=T$,
$S_{j+1}=TS_j-S_{j-1}$ and take the determinant of multiplication
by $T^2+4-4S_j$ in this quotient ring. This specifies each finite
calculation completely.

Finally $e=3$ gives $A=5-4C_z$, and for a primitive seventh root $z$,
\begin{equation}\label{eq:seven}
 (1+2C_{z^2})^2=5-4C_z.
\end{equation}
This follows by expanding and using $1+z+\cdots+z^6=0$.
It is the third alternative in Theorem~\ref{thm:arith}.

For completeness, sufficiency in the other alternatives is explicit:
$A=(C_x-2)^2$ if $z=x^{\pm1}$, while
$A=-3(x-x^{-1})^2$ if $z=x^{\pm2}$. In the latter case
$\sqrt{-3}\in E_m$ when $3\mid m$, and its product with
$x-x^{-1}$ is real. Identity~\eqref{eq:seven} handles the last
case. This finishes the arithmetic theorem.

\section{Geometry and exact equality cases}\label{sec:geometry}
The squared distance from $r\in\R$ to a vertex $x$ is
$1+r^2-rC_x$. An old squared chord is $2-C_z$ for $z\ne1$,
so a match is exactly \eqref{eq:quadratic}. For $r\ne0$, distinct
inversion classes $\{x,x^{-1}\}$ give distinct distances. Two old
values therefore come from distinct $C_x$; subtracting their
equations puts $r$ in $F_m$. Every match then has discriminant
$A=(2r-C_x)^2$, and Theorem~\ref{thm:arith} applies.

The first arithmetic family gives $r=1$ or $r=C_x-1$.
The second gives $r=-C_y$, with source classes represented by
$\omega y$ and $\omega^2y$, for a primitive cube root $\omega$.
The third gives $r=C_{z^2}$ or $-1-C_{z^2}$ with $\ord(z)=7$;
it uses only the source class of order $3$.
We check every possible collision among these radius families.

For a nontrivial odd root $w$ of order $d$, the trace field
$\Q(C_w)$ has degree $\varphi(d)/2$ and $\Tr(C_w)=\mu(d)$,
by pairing primitive roots in the Ramanujan sum. If
$C_x-1=-C_y$, their trace fields coincide. In common degree $D\ge2$,
both roots are nontrivial and the trace gives
$\mu(\ord x)+\mu(\ord y)=D$. The only possibility is $D=2$ with
both M\"obius values $1$; but the only odd order with $\varphi(d)=4$
is $5$, with M\"obius value $-1$. In degree one the trace values
are $-1$ (order $3$) and $2$ (order $1$). With $x\ne1$, the sole
solution is $C_x=-1,C_y=2,r=-2$. Both families then give the same
source class and the same chord, not a second old value.

Write $c_k=\zeta_7^k+\zeta_7^{-k}$, $k=1,2,3$. The three $c_k$
have degree three and trace $-1$; the three $-1-c_k$ have trace
$-2$. Within each set the entries are distinct, and the trace
separates the two sets. An equality with $C_w-1$ or $-C_w$ would
force $\varphi(\ord w)=6$, so the odd order is $7$ or $9$.
The corresponding traces of $C_w-1$ are $-4,-3$, and of $-C_w$
are $1,0$. Neither equals $-1$ or $-2$. Thus no exceptional radius
gets a second match from another family. The first family itself is
injective in the inversion class of $x$.

It remains to count the second family. For $r=-C_y$ the two source
classes $\omega y$ and $\omega^2y$ coincide precisely when $y=1$.
A source equals $1$ precisely when $y=\omega$ or $\omega^2$; this
is the excluded point $r=1$. In all other cases the corresponding
chord indices are $\omega^2y^2$ and $\omega y^2$. Neither is $1$;
they are unequal, and being inverses would imply $y^4=1$, hence
$y=1$ by odd order. The old values are therefore distinct. The
preceding collision checks forbid a third value.
There are $(m+1)/2$ inversion classes of $y$; removing the classes
of $1$ and of order $3$ gives $(m-3)/2$ points. This proves the
axis match assertion. The center has no old match, since a chord
equal to $1$ would require $C_z=1$, of even order $6$.

Every nonzero axis point has $(m+1)/2$ distances to vertices, so
subtracting at most two, or at most one if $3\nmid m$, gives $L_m$.
If a point has equal distances to two vertices it lies on their
perpendicular bisector, a polygon symmetry axis. Off all axes its
$m$ distances are distinct; at most $(m-1)/2$ are old, giving
$(m+1)/2>L_m$ new ones. Attainment for $3\mid m$ follows from the
double-match radii; for $3\nmid m$ use $r=C_x-1$ with $x\ne1$.
These radii are neither $0$ nor $1$. Formula~\eqref{eq:single}
then records every one-match point when $3\nmid m$ without the
unjustified assumption $r\in F_m$. This proves
Theorem~\ref{thm:geom} and the stated equality descriptions.

\section{The regular-core multiplicity consequence}
There are $k=(m-1)/2$ old lengths, each occurring exactly $m$ times
among the original unordered vertex pairs. If $t=1$ and the new
point is central, all $k+1$ distance multiplicities equal $m$, so
Corollary~\ref{cor:erdos} holds. Otherwise at least one added point
is noncentral, and the full set has $M\ge k+L_m$ distinct lengths.

If at most one length had multiplicity at most $n$, then
\[
 \binom n2\ge(M-1)(n+1)+1,
 \quad\text{hence}\quad M\le\lfloor n/2\rfloor.
\]
For $1\le t\le2L_m-2$ we have
$k+L_m>(m+t)/2$, a contradiction. The upper bounds
$2L_m-2=m-5$ or $m-3$ are exactly those stated. No assertion is
made for arbitrary point sets or for additions beyond this range.
Since two distinct lengths cannot both be the diameter, the conclusion
also supplies a subdiameter length of multiplicity at most $n$,
giving a negative answer to \cite[Problem~4(iv)]{ErdosPach1990}
on this class, as conjectured in \cite[Conjecture~4]{ErdosFishburn1995}.

To separate this uniform consequence from known small cases, recall that
the maximum size of a two-distance planar set is $5$, and the only
seven-point three-distance sets are a regular heptagon and a regular
hexagon with its center \cite[Theorem~1]{ErdosFishburn1996}.
For $n=6$, the only possible multiplicity vector with at least three
lengths and at most one length of multiplicity at most $6$ is
$(7,7,1)$, excluded by \cite[Theorem~5]{ErdosFishburn1995}.
For $n=7$, four or more lengths already force two rare lengths by
pair counting; the two classified three-distance configurations have
multiplicity vectors $(7,7,7)$ and $(12,6,3)$, respectively. Thus
neither small case is a new contribution of this corollary.

\section{Reproduction, verification and provenance}\label{sec:status}
\subsection*{Mathematical software and verification}
The package records the baseline commit, source hashes and certificate
outputs. Its fourteen norms, identities, complete divisor lists and
source-sign check use only standard Python; an independent recurrence
checks the ten norm-$3$ values. These finite checks do not replace
the general conductor argument or external classification.

The external Theorem~4.4 has computer-assisted components that we
have neither reimplemented nor formally verified. Our Lean development
checks eight general algebraic and valuation interfaces. Its report
specifies the toolchain, imports and unverified bridges. Neither
Theorem~\ref{thm:arith} nor Theorem~\ref{thm:geom} is proved in Lean;
their general arguments remain informal proofs for independent checking.

\subsection*{Contributions, AI use and review status}
Michael Haislip is the project initiator and coordinator. His role included
problem selection, research direction and constraints, methodological oversight,
resource authorization, coordination, and provision of research materials.
Research direction and methodological oversight describe project-level choices
and review requirements; they do not imply independent mathematical validation.
He is not a professional mathematician and has not independently verified the
mathematical proofs.

OpenAI Codex and Anthropic Claude made substantial contributions to mathematical
exploration, derivation, proof development and criticism, verification,
computational experimentation, literature investigation, and manuscript
development. This was substantive AI-assisted research, not merely copyediting.
Their respective execution and review capabilities are recorded: historical
Claude reasoning/code review is not described as independent computational
execution. Neither system is a human contributor or proposed human author.

No independent human mathematical peer review has occurred. Finite exact checks
and the polygon paper's partial Lean interfaces do not establish whole-theorem
formal verification or historical priority. No affiliation, credential,
endorsement, or human mathematical authorship is invented. Michael's contributor
role does not imply authorship of the proofs. Exact model versions are stated
only where supported by retained records.

Project contact: \href{mailto:michael.haislip.research@gmail.com}{michael.haislip.research@gmail.com}

\clearpage
\bibliographystyle{alpha}
\bibliography{sources}
\end{document}